\pdfoutput=1
\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.09in]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage{tcolorbox}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{example}[theorem]{Example}
\newtcolorbox{headline}{colback=blue!3!white,colframe=blue!55!black,
  boxrule=0.9pt,arc=2pt,left=7pt,right=7pt,top=3pt,bottom=5pt}
\newcommand{\Sch}{\mathfrak S}
\title[Positive mixed and equivariant Schubert products]{Positive formulas for mixed and equivariant\\
Schubert products via variable splitting}
\author{Matthew J. Samuel}
\email{matthew.samuel.math@gmail.com}
\begin{document}
\begin{abstract}
We give manifestly positive formulas for the mixed (triple) and the
equivariant structure constants of double Schubert polynomials. For
$a,b,t\in S_n$ and $k=\ell(a)+\ell(b)-\ell(t)$, the coefficient
$c^t_{a,b}(y;z)$ of $\Sch_t(x;y)$ in $\Sch_a(x;y)\Sch_b(x;z)$ is a
sum, over $k$-element sets $S$ of cells of an $n\times(n-1)$ grid,
of nonnegative integers $N_S$ times $\prod_{(i,j)\in S}(y_i-z_j)$.
A separate rule on the cells below the diagonal writes the
equivariant constant $c^t_{a,b}(y;y)$ as a nonnegative combination of
products of distinct roots $y_i-y_j$ with $i>j$, so Graham positivity
holds term by term. The multiplicities count standard monomials of an
explicit monomial ideal. The formulas come from splitting the single
double Schubert polynomial of a lifted permutation into odd and even
variables, using the product--splitting equivalence; the underlying
rule gives the same kind of positive formula for mixed and equivariant
splitting coefficients for every interleaving of the variables.
\end{abstract}
\maketitle

\section{Introduction}
Write
\begin{equation}\label{eq:triple}
 \Sch_a(x;y)\,\Sch_b(x;z)=\sum_t c_{a,b}^t(y;z)\,\Sch_t(x;y)
\end{equation}
for the product of two double Schubert polynomials in different
parameter alphabets $y=(y_1,y_2,\ldots)$ and $z=(z_1,z_2,\ldots)$.
The coefficients $c^t_{a,b}(y;z)$ are the mixed, or triple, Schubert
structure constants. At $z=y$ they are the equivariant structure
constants of the flag variety, and at $y=z=0$ the ordinary Schubert
structure constants. Our main result is an explicit positive formula
for every triple $a,b,t$; any triple lies in a common $S_n$.

\begin{headline}
\begin{theorem}[Positive mixed and equivariant products]\label{th:main}
Let $a,b,t\in S_n$ and $k=\ell(a)+\ell(b)-\ell(t)$. There are
nonnegative integers $N_S^{\mathrm{mix}}$ and $N_S^{\mathrm{eq}}$,
given by Construction~\ref{con:main}, such that
\[
 c_{a,b}^t(y;z)=
 \sum_{\substack{S\subseteq[n]\times[n-1]\\|S|=k}}
   N_S^{\mathrm{mix}}\prod_{(i,j)\in S}(y_i-z_j)
\]
and
\[
 c_{a,b}^t(y;y)=
 \sum_{\substack{S\subseteq\{(i,j):\,n\ge i>j\ge1\}\\|S|=k}}
   N_S^{\mathrm{eq}}\prod_{(i,j)\in S}(y_i-y_j).
\]
Thus each mixed constant is a nonnegative integer combination of
products of $k$ distinct differences $y_i-z_j$, and each equivariant
constant is a nonnegative integer combination of products of $k$
distinct roots $y_i-y_j$ with $i>j$.
\end{theorem}
\end{headline}

Both the mixed and the equivariant constants were known to be
positive. Graham proved that $c^t_{a,b}(y;y)$ is a polynomial with
nonnegative coefficients in the differences $y_{i+1}-y_i$
\cite{graham2001positivity}, and mixed positivity was established in
\cite{gao2025grahampositivitytripleschubert}. Explicit positive rules
were known for special families, such as equivariant puzzles for
Grassmannians \cite{knutson2003puzzles} and the Molev--Sagan rule for
factorial Schur functions \cite{molev1999littlewood}.
Theorem~\ref{th:main} gives such a rule for all triples.

The two formulas are separate. Setting $z=y$ in the first
introduces differences $y_i-y_j$ with $i<j$, and positivity would
then be visible only after cancellation. The second is computed on
its own triangular grid, so each of its terms is already a product of
positive roots. Both sums are empty when $k<0$, and at $k=0$ they
reduce to the single count $N_\varnothing$, which is the ordinary
structure constant.

The multiplicities are defined as follows. Write $\omega=[n,\ldots,1]$
for the longest element of $S_n$ and $e_1,e_2,\ldots$ for the
standard basis vectors.

\begin{construction}[The multiplicities]\label{con:main}
Put $N=2n-1$. Lift the data to $S_N$ by
\[
 t^\sharp=[t(n),\,n+1,\,t(n-1),\,n+2,\,\ldots,\,t(2),\,2n-1,\,t(1)],
 \qquad a\omega,\qquad b\omega .
\]
\begin{enumerate}
\item \emph{Frames.} For $s\in S_N$ let $C_s$ be the $N\times N$
matrix whose column $p$ is
$e_{s(p)}+\sum_q f_{pq}e_{s(q)}$, the sum over $q>p$ with
$s(q)<s(p)$. Use disjoint sets of frame variables for $C_{a\omega}$
and $C_{b\omega}$, and denote all of them by $f$.
\item \emph{Nodes.} Let $M=(m_{ij})$ be a generic $N\times N$ matrix
in the mixed case, and a lower unitriangular matrix with free entries
$m_{ij}$, $i>j$, in the equivariant case. Each free entry is a node.
\item \emph{Interleaving.} Let $H$ be the $N\times N$ matrix whose
odd-numbered columns are the successive columns of $C_{a\omega}$ and
whose even-numbered columns are the successive columns of
$MC_{b\omega}$.
\item \emph{Rank conditions.} Let $I\subseteq\mathbb Q[f,m]$ be the
ideal generated, for all $p,q\in[N]$, by the $(r+1)$-minors of the
northwest $q\times p$ submatrix of $H$, where
$r=\#\{h\le p:t^\sharp(h)\le q\}$.
\item \emph{Initial ideal.} Fix an order of the variables. Let
$J=\operatorname{in}(I)$ for the block order that compares
$f$-monomials first and then $m$-monomials, using graded reverse
lexicographic order within each block.
\item \emph{Count.} For a set $S$ of $k$ nodes, set $m_{ij}=1$ for
every node $(i,j)\notin S$ in the minimal generators of $J$. Then
$N_S$ is the number of monomials in $f$ and $m_S$ divisible by none
of the resulting generators; $N_S=0$ if a generator becomes $1$.
\end{enumerate}
\end{construction}

Theorem~\ref{th:main} includes the assertions that these counts are
finite and that $N_S=0$ whenever $S$ contains a node outside the
displayed range. Individual multiplicities may depend on the chosen
order of variables; the theorem holds for every choice.

\begin{example}\label{ex:intro}
Let $a=1432$, $b=2413$, $t=3412$, so $k=2$. The lifted data are
$t^\sharp=2516473$, $a\omega=2341$ and $b\omega=3142$. Order the
frame variables of $C_{a\omega}$ before those of $C_{b\omega}$, each
lexicographically by the pair $(p,q)$, and the nodes row by row.
Then the two rules give
\begin{align*}
 c_{a,b}^t(y;z)&=(y_1-z_3)(y_4-z_1)+(y_3-z_1)(y_4-z_1)
   +(y_4-z_1)(y_4-z_2)\\
 &=(y_4-z_1)(y_1+y_3+y_4-z_1-z_2-z_3),\\
 c_{a,b}^t(y;y)&=(y_3-y_2)(y_4-y_1)+(y_4-y_3)(y_4-y_1)
   =(y_4-y_1)(y_4-y_2).
\end{align*}
At $z=y$ the first mixed term contains the negative root $y_1-y_3$;
the triangular grid avoids it.
\end{example}

\subsection*{Outline of the proof}
The argument has three steps.
\begin{enumerate}
\item \emph{From a product to a split.} By the product--splitting
equivalence \cite{samuel2026dominant}, applied to a doubled
staircase, $c^t_{a,b}(y;z)$ is the coefficient of
$\Sch_{a\omega}(x_{\mathrm{odd}};y)\Sch_{b\omega}(x_{\mathrm{even}};z)$
in the single polynomial $\Sch_{t^\sharp}(x;y)$, after negating both
parameter alphabets (Section~\ref{sec:setup}).
\item \emph{A split as a pushforward.} This splitting coefficient is
the equivariant class of the projection, to the representation of
node matrices $M$, of the locus where the interleaved frames satisfy
the rank conditions of $t^\sharp$. The proof uses a smooth pullback of
a matrix Schubert variety \cite{knutson2005grobner}, the flagged
degeneracy locus formula \cite{splitFultonFlags} and Bott--Samelson
pushforwards \cite{brion2005lectures}.
\item \emph{A positive degeneration.} Gr\"obner degeneration with the
block order turns the projected cycle into a nonnegative combination of
coordinate subspaces, each with class a product of node weights.
Its coefficients are the counts $N_S$ (Section~\ref{sec:proof}).
A short positivity argument then confines the contributing nodes to
the displayed ranges (Section~\ref{sec:main-proof}).
\end{enumerate}
The argument does not use the positivity theorems of
\cite{graham2001positivity} or
\cite{gao2025grahampositivitytripleschubert}, so it gives independent
proofs of both.

Steps (2) and (3) apply to every interleaving of the variables, not
only odd/even. Theorem~\ref{th:nodes} is the corresponding positive
formula for mixed and equivariant splitting coefficients of an
arbitrary double Schubert polynomial into two alphabets, and
Theorem~\ref{th:main} is its doubled-staircase case.
Section~\ref{sec:other} records two complementary weighted formulas: a
signed Cauchy-type expansion and a local rule with a fixed number of
weighted steps.

\section{Splitting coefficients and the doubled staircase}\label{sec:setup}
Choose a set $A$ of positions among the positive integers and put
$B=\mathbb Z_{>0}\setminus A$. Write $A(i)$ and $B(i)$ for the
$i$-th smallest elements of the two sets, when they exist.
The \emph{alphabets} $x_A=(x_{A(1)},x_{A(2)},\ldots)$ and
$x_B=(x_{B(1)},x_{B(2)},\ldots)$ are the two ordered lists of
variables, stopping at the last element for a finite set.
Encode each position by the letter $\mathtt{A}$ if it belongs to $A$,
and $\mathtt{B}$ otherwise. For example the word $\mathtt{ABABBA}$
means that positions $1,3,6$ belong to $A$ and $2,4,5$ to $B$. The
letter at a position is called its color. The word's continuation is
immaterial if all variables used by the source and both targets occur
in these positions. If an alphabet is finite, exclude targets with a
descent past its size.

Define the mixed splitting coefficients by
\[
 \Sch_w(x;y)=\sum_{u,v}P_w^{u,v}(y;z)\,\Sch_u(x_A;y)\,\Sch_v(x_B;z).
\]
The equivariant case is $z=y$, and $d_w^{u,v}(A)=P_w^{u,v}(0;0)$ is
the ordinary splitting coefficient of $\Sch_w(x)$ in the basis
$\Sch_u(x_A)\Sch_v(x_B)$. By homogeneity $P_w^{u,v}$ is zero if
$k=\ell(w)-\ell(u)-\ell(v)<0$, and otherwise it is homogeneous of
degree $k$ in the parameters; at $k=0$ it equals $d_w^{u,v}(A)$.

\subsection{The product--splitting equivalence}
Use the product convention \eqref{eq:triple}. Choose a dominant
permutation $\mu$ with $\ell(w\mu)=\ell(\mu)-\ell(w)$, and define
$\mu_A,\mu_B$ as in the product--splitting equivalence
\cite{samuel2026dominant}. That equivalence gives the exact
coefficient:
\[
 P_w^{u,v}(y;z)=
 \begin{cases}
 c_{u\mu_A,v\mu_B}^{w\mu}(-y;-z),
 &\ell(u\mu_A)=\ell(\mu_A)-\ell(u),\
  \ell(v\mu_B)=\ell(\mu_B)-\ell(v),\\
 0,&\text{otherwise.}
 \end{cases}
\]

\subsection{The doubled staircase}
Let $a,b,t\in S_n$, let $\omega$ be the reversal in $S_n$, and use
odd/even colors. The dominant permutation $\eta$ with code
$2(n-1,n-2,\ldots,0)$ has window
$[2n-1,2n-3,\ldots,1,2,4,\ldots,2n-2]$. Its diagram repeats each
staircase column twice, so $\eta_A=\eta_B=\omega$, and
\[
 t^\sharp=t\eta^{-1}=[t(n),n+1,t(n-1),n+2,\ldots,t(2),2n-1,t(1)].
\]
The letters $1,\ldots,n$ occur in decreasing order in $\eta^{-1}$,
giving $\ell(t^\sharp)=\ell(\eta)-\ell(t)$. The other length
conditions hold because $\omega$ is longest. Since
$(a\omega)\eta_A=a$, $(b\omega)\eta_B=b$ and $t^\sharp\eta=t$, the
product--splitting equivalence specializes to
\begin{equation}\label{eq:double-odd-even}
 \boxed{\displaystyle
 c_{a,b}^t(y;z)=P_{t^\sharp}^{a\omega,b\omega}(-y;-z).}
\end{equation}
As $\ell(\eta)=2\ell(\omega)$, the degree of the right side is
$\ell(t^\sharp)-\ell(a\omega)-\ell(b\omega)=\ell(a)+\ell(b)-\ell(t)$.
At $y=z=0$ this is the ordinary identity
\begin{equation}\label{eq:doubled}
 c^t_{a,b}=d_{t^\sharp}^{a\omega,b\omega}(A).
\end{equation}
Thus odd/even splitting in the double Schubert basis computes the
mixed structure constants directly. In factorial-Schur specializations these are
the Molev--Sagan coefficients. Whenever the lifted factors have
separated descents, the positive formula of
\cite[Theorem~3.1]{samuelmolev} applies directly. The next section
gives a positive rule for arbitrary triples.

\section{Positive node rules for splits}\label{sec:nodes}
We now give the general rule on which Theorem~\ref{th:main} rests.
It applies to every interleaving.

Take $w,u,v\in S_n$, padding with fixed points as needed. Use the first
$n$ colors, extending the word arbitrarily past the last descent of
$w$. Suppose $k=\ell(w)-\ell(u)-\ell(v)\ge0$. Choose one of two
matrices $M$, with one node for each free entry $m_{ij}$:
\[
\begin{array}{c|c|c|c}
 & M & \text{nodes }(i,j)&\lambda_{ij}\\\hline
 \text{mixed}&\text{generic }n\times n&1\le i,j\le n&z_j-y_i\\
 \text{equivariant}&\text{lower unitriangular}&1\le j<i\le n&y_j-y_i
\end{array}
\]

For a permutation $s$ make a frame $C_s$ with column $a$ equal to
\[
 e_{s(a)}+\sum_{\substack{b>a\\s(b)<s(a)}} f_{ab}e_{s(b)}.
\]
Use disjoint variables for $C_u,C_v$, denoting all their variables
by $f$. Form $H$ by taking the next column of $C_u$ at each $A$ and
the next column of $MC_v$ at each $B$. In $\mathbb Q[f,m]$ impose
\begin{equation}\label{eq:node-ranks}
 \operatorname{rank} H_{[q],[p]}\le r_w(q,p)
 :=\#\{a\le p:w(a)\le q\}\qquad(1\le p,q\le n).
\end{equation}
Let $I$ be the ideal of the corresponding $(r_w(q,p)+1)$-minors.
Compute $J=\operatorname{in}(I)$ with a block order comparing the
$f$-monomials first, then the $m$-monomials, using graded reverse
lexicographic order in each block. In general $J$ is larger than the
ideal generated by the leading terms of the minors.

Mark a set $S$ of $k$ distinct nodes. In the monomial generators of
$J$ erase every factor $m_{ij}$ outside $S$ (set it to $1$).
Keep all frame variables. Let $N_S$ count the monomials in
$f$ and $m_S$ divisible by none of the resulting generators.
A generator $1$ gives $N_S=0$.

\begin{theorem}[Node weights]\label{th:nodes}
For either grid the counts are finite, and for every interleaving
\[
 \boxed{\displaystyle
 \sum_{|S|=k}N_S\prod_{(i,j)\in S}\lambda_{ij}
 =
 \begin{cases}
 P_w^{u,v}(y;z)&\text{on the mixed grid},\\
 P_w^{u,v}(y;y)&\text{on the triangular grid}.
 \end{cases}}
\]
In particular, each summand uses a node at most once. At $k=0$ the
only set is empty and its multiplicity is $d_w^{u,v}(A)$.
\end{theorem}

In the triangular
case view $(i,j)$ as an arrow $j\to i$ on the parameter labels.
Its weight is the sum $\sum_{h=j}^{i-1}(y_h-y_{h+1})$ over the cuts
it crosses. For products see Theorem~\ref{th:main}, which negates
both parameter alphabets.

\begin{example}\label{ex:nodegrid}
Let $w=25134$, $u=v=21$ and split odd/even. The first two columns
are $ae_1+e_2$ and $M(be_1+e_2)$. The top row of both must vanish
and the first four rows must have rank at most one. Thus
\[
 I=(a,\ bm_{11}+m_{12},\ bm_{31}+m_{32},\ bm_{41}+m_{42}).
\]
With node variables in row-major order, the mixed initial ideal is
generated by $a$, the three $bm_{i1}$, and
$m_{i2}m_{h1}$ for $i<h$ in $\{1,3,4\}$ (the last three come from
eliminating $b$). The contributing pairs, writing $ij$ for $(i,j)$,
are $\{12,32\},\{12,41\},\{31,41\}$, each with multiplicity one.
Consequently
\[
 P_{25134}^{21,21}(y;z)=
 (z_2-y_1)(z_2-y_3)+(z_2-y_1)(z_1-y_4)+(z_1-y_3)(z_1-y_4).
\]
On the triangular grid the ideal is $(a,b,m_{32},m_{42})$.
The single pair $\{32,42\}$ gives $(y_2-y_3)(y_2-y_4)$ directly.
\end{example}

\subsection{Proof of the node rule}\label{sec:proof}
We first realize the coefficient as a pushforward to the space of
matrices. Then we explain why the block order computes this
pushforward, including its multiplicities.

\begin{proof}[Proof of Theorem~\ref{th:nodes}]
Work over $\mathbb C$, which does not change the initial monomials.
Let $E,F$ be coordinate spaces of dimension $n$ with diagonal torus
weights $-y_i,-z_j$, respectively. In the triangular case identify
$F=E$ and use the diagonal torus acting by conjugation on $M$.
In the mixed case it acts on $M:F\to E$ by change of bases in the
two spaces independently. The matrix space $V$ is a representation
with the stated node weights, using $M-1$ as coordinates in the
triangular case. Put $D=\dim V$.

Write $X_s$ for the closure of the upper triangular orbit of the
coordinate flag $s$, of dimension $\ell(s)$, with open cell
parametrized by $C_s$. On $X_u(E)\times X_v(F)\times V$ impose
\eqref{eq:node-ranks} using adapted frames for the two flags.
This is well defined: the first $p$ columns give the map
\[
 U_{\#(A\cap[p])}\oplus W_{\#(B\cap[p])}
 \xrightarrow{\ (1,M)\ } E \longrightarrow E_{\mathrm{top}\ q},
\]
where $U,W$ are the tautological flags and the last map retains
the first $q$ coordinates. Denote the locus by $Z$.

\emph{Expected dimension.}
On every pair of upper triangular cells, allow arbitrary adapted
frames $P,Q$ and additionally multiply the shuffled matrix on the
left by a lower unitriangular matrix $L$. These extra choices do
not change the rank tests. The map to matrices with shuffled
columns from $LP,LMQ$ is smooth. Indeed, before selecting columns,
the left upper triangular variations of $P$ and the variations of
$L$ span all variations of $LP$: after translation to the identity
the strictly lower and upper triangular Lie algebras sum to all
matrices. Holding $L$ fixed, in the mixed case varying $M$ gives
every variation of $LMQ$ since $Q$ is invertible. In the triangular
case the same Lie algebra argument applies to $M,Q$. Finally
selecting and shuffling columns is a surjective linear projection.
Thus on every cell pair we pull back the matrix Schubert variety
of codimension $\ell(w)$ \cite{knutson2005grobner} smoothly after
adding the frame and $L$ choices, themselves smooth parameters.
Hence the locus on that pair is empty or reduced of the expected
dimension. Only the open pair can contribute in dimension $D-k$.

\emph{Extracting the coefficient.}
The flagged degeneracy locus formula \cite{splitFultonFlags}
therefore gives the dimension-$(D-k)$ cycle of $Z$ by capping
with $\Sch_w(x;y)$, where the $x$'s are the negatives of the
successive line Chern classes of $U,W$ in shuffled order.
Here one can apply the ordinary formula on finite-dimensional
approximations to the torus classifying space; the rank tests and
codimensions are unchanged locally on the base. Our signs and
indexing use the dual map, so the shuffled flag gives the quotient
variables and the top-row quotients give the parameter variables.
Integration over $X_s$ extracts the coefficient of $\Sch_s$ in
the corresponding double basis: along a reduced word for $s$,
the successive projective-line pushforwards on a Bott--Samelson
resolution apply the divided differences removing that word on
the right, followed by evaluation at the coordinate flag
\cite{brion2005lectures}. On $\Sch_d$ this gives zero unless the
word is a reduced suffix of $d$, and any nonidentity remainder
vanishes at that flag. Thus proper projection to $V$ gives exactly
the claimed $P$ in the equivariant Chow ring of $V$.

\emph{Computing the projected cycle.}
Boundary strata have smaller dimension, so to compute the generic
degrees of this projection it suffices to use the open pair, with
coordinate ring $R=\mathbb C[m,f]/I$. Set $A_0=\mathbb C[m]$.
The closure of the image has ideal $I\cap A_0$ and dimension at
most $D-k$. At a codimension-$k$ generic point $\mathfrak p$ of
this image, the pushforward multiplicity is
$\operatorname{length}_{(A_0)_{\mathfrak p}}R_{\mathfrak p}$.
Indeed the fiber there is zero-dimensional, and the length counts
the generic degrees over that point. Components with smaller image
push forward to zero.

Filter $R$ as an $A_0$-module by the ordered frame monomials
$f^\alpha$, taking spans of initial segments. The quotient at
$f^\alpha$ is $A_0/J_\alpha$, where $J_\alpha$ consists of the
coefficients of $f^\alpha$ in relations with no larger frame term.
All these ideals contain $I\cap A_0$ and are torus homogeneous
since the frame coordinates are torus eigenvectors. Localization
at each of the above generic points gives a finite-length module,
so only finitely many quotients contribute there. By additivity of
lengths the projected cycle is the sum of the codimension-$k$
cycles of $A_0/J_\alpha$. The character of the frame monomial does
not affect cycle multiplicities.

Gr\"obner degeneration preserves the equivariant class of each such
cycle \cite{knutson2005grobner}. By the block order,
\[
 m^\beta\in\operatorname{in}(J_\alpha)
 \quad\Longleftrightarrow\quad f^\alpha m^\beta\in J.
\]
For a monomial ideal the components of codimension $k$ are coordinate
spaces $m_S=0$ of class $\prod_{ij\in S}\lambda_{ij}$, provided
there are no components of smaller codimension, as here. Their
multiplicities are lengths after inverting the other coordinates,
computed by erasing those variables and counting standard monomials
in $m_S$. Summing over $\alpha$ gives exactly $N_S$. Equivalently,
after erasure the quotient in $f,m_S$ is zero or zero-dimensional:
any surviving positive-dimensional coordinate space would give a
component of $\mathbb C[m,f]/J$ of dimension greater than $D-k$.
This proves finiteness and the formula.
\end{proof}

\subsection{Proof of Theorem~\ref{th:main}}\label{sec:main-proof}
\begin{proof}
Apply Theorem~\ref{th:nodes} with $N=2n-1$ in place of $n$ to
$w=t^\sharp$, $u=a\omega$, $v=b\omega$, with odd/even colors. Both
targets have descents within their alphabets, the $A$ columns of $H$
are the odd ones, and the rank function in \eqref{eq:node-ranks} is
that of $t^\sharp$, so the construction is exactly
Construction~\ref{con:main}. By Section~\ref{sec:setup} the degree is
$k=\ell(a)+\ell(b)-\ell(t)$. By \eqref{eq:double-odd-even},
$c^t_{a,b}(y;z)$ is the mixed node sum after the substitution
$(y,z)\mapsto(-y,-z)$, which turns each weight $z_j-y_i$ into
$y_i-z_j$. On the triangular grid the same substitution turns
$y_j-y_i$ into $y_i-y_j$ with $i>j$, and gives $c^t_{a,b}(y;y)$.
This proves both formulas, with $S$ ranging over all $k$-sets of
nodes of the $N\times N$ grid, and the finiteness of the counts.

It remains to show that $N_S=0$ when $S$ has a node outside the
displayed range. The constant $c^t_{a,b}(y;z)$ involves only
$y_1,\ldots,y_n$ and $z_1,\ldots,z_{n-1}$: the factor $\Sch_b(x;z)$
uses only $z_1,\ldots,z_{n-1}$, and the coefficient of $\Sch_t(x;y)$
in \eqref{eq:triple} is obtained by applying divided differences in
$x_1,\ldots,x_n$ and then setting $x_i=y_i$ for $i\le n$.

In the mixed sum suppose that some $S$ with $N_S>0$ has a node in
row $i>n$. Differentiate with respect to $y_i$ and evaluate at
$y=(1,1,\ldots)$, $z=0$, where every weight equals one. A term
$N_S\prod_{(h,j)\in S}(y_h-z_j)$ contributes $N_S$ times its number of
nodes in row $i$. The derivative is therefore positive, contradicting
independence from $y_i$. The same argument with
$\partial/\partial z_j$, which gives a negative value, excludes
columns $j\ge n$.

In the equivariant sum let $m$ be the largest index occurring in a
node of some $S$ with $N_S>0$, and suppose $m>n$. Every node
containing $m$ is then $(m,j)$ with $j<m$, so $y_m$ occurs in the
weights only with coefficient $+1$. At $y_h=h$ all weights are
positive, and differentiating with respect to $y_m$ gives a positive
value, again a contradiction.
\end{proof}

\section{Complementary weighted formulas}\label{sec:other}
The formulas in this section are not used in the proof of
Theorem~\ref{th:main}. They express the same splitting coefficients
through ordinary splitting coefficients and through local steps.

\subsection{A signed formula through ordinary splits}
Write $r\cdot q=w$ for $rq=w$ with $\ell(r)+\ell(q)=\ell(w)$, and
use a dot in any product to impose the same length condition. The
generalized Cauchy identity
\cite{kirillov2004cauchy,samuel2026dominant} gives
\begin{equation}\label{eq:cauchy-weight}
 P_w^{u,v}(y;z)=\sum_{r\cdot q=w}\ \sum_{a,b}
 (-1)^{\ell(r)}\Sch_{r^{-1}}(y)\,
 d_q^{a\cdot u,b\cdot v}\,\Sch_a(y)\Sch_b(z).
\end{equation}
Here all three polynomial weights on the right are \emph{ordinary}
Schubert polynomials, and only terms with $\ell(r)+\ell(a)+\ell(b)=k$
can contribute. Indeed, first use Cauchy to write
$\Sch_w(x;y)=\sum_{r\cdot q=w}\Sch_r(0;y)\Sch_q(x)$, where
$\Sch_r(0;y)=(-1)^{\ell(r)}\Sch_{r^{-1}}(y)$. Expand $\Sch_q(x)$ by
its ordinary splitting coefficients, then use Cauchy in each target
alphabet: the coefficient of $\Sch_u(x_A;y)$ in
$\Sch_{a\cdot u}(x_A)$ is $\Sch_a(y)$, and similarly for $B$ with
parameters $z$. This proves \eqref{eq:cauchy-weight}. In degree zero
it reduces to $d_w^{u,v}(A)$. In general it is \emph{signed}; the
positive formulas are Theorems~\ref{th:main} and~\ref{th:nodes}.

There are positive specializations in every degree. For
example, if $y_i=Y$ for all $i$, simultaneous translation of the
variables and parameters gives $\Sch_w(x;Y)=\Sch_w(x-Y)$. Splitting
this ordinary polynomial and changing basis just in $B$ gives
\[
 P_w^{u,v}(Y;z)=\sum_b d_w^{u,b\cdot v}\,\Sch_b(z-Y),
 \qquad z-Y=(z_1-Y,z_2-Y,\ldots).
\]
These are positive polynomial weights on ordinary splitting
coefficients.

\subsection{A local rule with a fixed number of weighted steps}
There is a second way to see where the parameters enter, without
evaluating the three Schubert polynomials in \eqref{eq:cauchy-weight}.
Pull the finitely many relevant variables $X_h=x_{B(h)}$ in decreasing
position order by the single-variable pull formula in
\cite{samuel2026dominant}. Keep each pull chain whose remaining
index is $u$. Its contribution before changing the $B$-basis is
$\prod_h\prod_{j\in Q_h}(X_h-y_j)$, where $Q_h$ is the set of
parameter indices recorded by that pull.

Read these factors in any fixed order. Start a permutation $p$ at the
identity. For the factor $X_h-y_j$ take one of the following steps;
$t_{ab}$ swaps positions $a,b$:
\[
\begin{array}{c|c}
 \text{step}&\text{weight}\\\hline
 p\longrightarrow p&z_{p(h)}-y_j\\
 p\longrightarrow pt_{hb}\quad(h<b,\ \ell(pt_{hb})=\ell(p)+1)&+1\\
 p\longrightarrow pt_{ah}\quad(a<h,\ \ell(pt_{ah})=\ell(p)+1)&-1
\end{array}
\]
Sum the products of the step weights over all chains and all paths
ending at $v$. The result is $P_w^{u,v}(y;z)$: the table is precisely
multiplication of $\Sch_p(X;z)$ by $X_h-y_j$, by subtracting the
equivariant Monk formulas for the divisors at $h$ and $h-1$ (the
divisor at zero is zero). Each pull chain has $\ell(w)-\ell(u)$
factors, and every path ending at $v$ uses $\ell(v)$ covers.
Thus \emph{exactly $k$ steps stay put}; their weights account for
the entire parameter degree. The negative cover is why this is not
a general positive rule.

There is a sufficient test for positive mixed weights. If on every
pull chain ending at $u$ each $h$ with $Q_h\ne\varnothing$ satisfies
$v([h-1])=[h-1]$, then no path ending at $v$ uses a negative cover.
Indeed every intermediate permutation lies in the Bruhat interval
$[1,v]$. By the subword criterion all permutations in that interval
preserve $[h-1]$ whenever $v$ does. A cover $p\to pt_{ah}$ with
$a<h$ would break this property. In particular, if $v=1$, all paths
are stationary and the positive mixed weight of a pull chain is simply
$\prod_h\prod_{j\in Q_h}(z_h-y_j)$, in every degree.

\begin{example}[A quadratic mixed weight]
For a single pull chain with even target $1$, take
$\Sch_{23451}(x;y)=\prod_{h=1}^4(x_h-y_1)$.
Its odd-position factors are exactly $\Sch_{231}(x_A;y)$, so
\[
                P_{23451}^{231,1}(y;z)=(z_1-y_1)(z_2-y_1).
\]
\end{example}

\section*{Declaration of generative AI and AI-assisted technologies}
The product--splitting equivalence on which this paper rests is the
author's earlier work \cite{samuel2026dominant}. The majority of the
new argument in this paper was generated by GitHub Copilot, used through
the Copilot SDK in VS Code, under the author's direction. The AI also
drafted most of the text and wrote the computer code used to check
the results. The author set the problems and the direction
of the work and edited the manuscript, and takes full responsibility
for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}